\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=240mm,centering,headheight=14pt,headsep=6mm]{geometry}
\usepackage{tikz,enumitem,fancyhdr}
\definecolor{ink}{HTML}{183D59}
\definecolor{teal}{HTML}{036D70}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Frederico Cançado, Gabriel Coutinho, Thomás Jung Spier},pdftitle={Perfect state transfer at distance d in graphs of quadratic order}}
\usepackage{bookmark}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\sfpart}{\operatorname{sf}}
\newcommand{\topb}{b_\star}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\half}{\tfrac12}
\newcommand{\1}{\mathbf 1}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Perfect state transfer at distance $d$\\[3pt] in graphs of quadratic order\par}
\vspace{12pt}
{\large Frederico Cançado$^{1}$\qquad Gabriel Coutinho$^{1}$\qquad Thomás Jung Spier$^{2}$\par}
\vspace{6pt}
{\small $^{1}$Departamento de Ciência da Computação, Universidade Federal de Minas Gerais,\\
Belo Horizonte, MG, Brazil\\[2pt]
$^{2}$Departamento de Matemática, Universidade Federal de Santa Catarina,\\
Florianópolis, SC, Brazil\par}
\end{center}
\begin{abstract}
We prove that the minimum number of vertices in a simple graph with perfect state transfer grows quadratically with the transfer distance. Our graphs also attain the optimal cubic order of growth for the number of edges. We construct them by realizing a fixed multiple of the Krawtchouk path through a pseudo-equitable partition. Ordinary equitable partitions require exponentially many vertices for the same quotient.
\end{abstract}
\section{Introduction}
For a finite simple graph $G$ with adjacency matrix $A$, let $U(t)=\exp(-\ii tA)$.
We say there is \emph{perfect state transfer} from $u$ to $v$ at time $\tau>0$
if $U(\tau)e_u=\gamma e_v$ for some $|\gamma|=1$.
How few vertices can a connected graph have if the two vertices are to be at distance $d$?
Write $m(d)$ for this minimum. We prescribe the distance exactly and allow the time to vary.

The $d$-cube transfers between antipodes at time $\pi/2$, but has $2^d$ vertices.
Kay~\cite{Kay} studied how to reduce this cost by changing a graph while retaining
the walk seen from its endpoints. Coutinho and Guo~\cite[Section~2]{CG} asked whether polynomial
growth is possible, and whether the cubic lower bound on the number of edges
from~\cite{Size} can be improved to a larger power of the diameter.
Our construction gives the optimal powers for both parameters. It uses only edges of weight one.

\begin{thm}\label{main}
For every $d\ge2$ there is a simple connected bipartite graph of diameter $d$
with perfect state transfer between two vertices at distance $d$.
Every distance layer from the transmitting vertex has $O(d)$ vertices.
The graph has $O(d^2)$ vertices and $O(d^3)$ edges, and the transfer time can be taken to be $\pi/8192$, independently of $d$.
Conversely, any simple graph with transfer at distance $d$ has at least
$d^2/(\sqrt{2}\pi)$ vertices and $d^3/(2\pi^2)$ edges.
\end{thm}

Thus $m(d)=\Theta(d^2)$, with the same order even if we require transfer across the diameter. For $d=1$ one can use $K_2$ at time $\pi/2$.
The upper bounds answer Open Problems 2.1 and 2.2 of~\cite{CG}: no exponent larger than three works as a universal edge lower bound in terms of diameter.
The constants in the construction are chosen for the proof; the estimates are asymptotic.

\subsection{The inverse problem}
A weighted path is represented by a symmetric tridiagonal matrix with zero diagonal and positive entries just above and below it. Given such a path, how small can a simple graph be if a partition of its vertices is to have this symmetrized quotient, with singleton endpoint cells? How does the answer change if we allow positive, nonconstant weights on the vertices of a cell?

We consider one family in detail. Write $J_d$ for the matrix on $0,\ldots,d$
whose successive edge weights are
\begin{equation}\label{coupling}
 a_i=\sqrt{i(d+1-i)},\qquad 1\le i\le d .
\end{equation}
In both versions of the inverse problem we prescribe \emph{the same} quotient $tJ_d$.
For any positive integer $t$ and $d\ge2$, let $P_t(d)$ and $E_t(d)$ denote the minimum orders for pseudo-equitable and ordinary equitable partitions, respectively.
\begin{thm}\label{separation}
For $t=4096$,
\[
 P_t(d)=\Theta(d^2),\qquad E_t(d)=2^{d+o(d)}.
\]
\end{thm}
The scale is part of the assertion. A scalar changes the transfer time and may also change the cost of a realization. In particular the first layer must have exactly $t^2d$ vertices: the norm of $Ae_u$ is both the square root of the degree of the initial vertex $u$ and the first coupling.

\paragraph{Formal verification.}
The Lean~4.24.0 proofs of Theorems~\ref{main} and~\ref{separation}
use \mbox{mathlib~v4.24.0}. See
\href{https://github.com/frederico-cancado/quadraticPST/blob/8f0e64b582368ae7b08c6829145a46536c97c645/Paper.lean}{\texttt{Paper.lean}}
in the \href{https://github.com/frederico-cancado/quadraticPST}{\texttt{quadraticPST} repository}
at \href{https://github.com/frederico-cancado/quadraticPST/tree/8f0e64b582368ae7b08c6829145a46536c97c645}{commit~\texttt{8f0e64b}}.

\subsection{Outline of the construction}
The hypercube suggests keeping just one unit vector on each layer. If its entries may vary, a single vertex can carry as much squared norm as many vertices with smaller entries. We use powers of two for the unnormalized vectors on the first half of the intermediate graph. The difficulty is to prescribe the action of the adjacency matrix in \emph{both} directions between successive layers.

The key is to choose the two directional factors so that successive squared norms grow like binomial coefficients, up to a fixed geometric factor. This limits the number of binary levels to a linear function of $d$. To build one new layer, we first settle row parities at increasing powers of two. One residue correction per level reduces the remaining capacities to binary expansions. The largest columns absorb the remaining mass; an elementary exchange argument keeps their entries bounded. A separate count of the parity corrections gives a contraction: a new layer costs at most half the previous order plus $O(d)$ vertices.

We build the first half for even $d$, then reflect it. First we allow small integer edge weights. Each internal vertex is subsequently replaced by a fixed number of vertices and each integer weight by a regular bipartite graph. For odd $d$ we take a Cartesian product with a fixed graph of diameter three and combine the layers of equal total distance. The quotient is again precisely $tJ_d$.

\section{The walk seen from one vertex}\label{walk}
A partition $V_0,\ldots,V_d$ is \emph{pseudo-equitable} if there are unit vectors $x_i$, supported on $V_i$ and strictly positive there, such that
\begin{equation}\label{inter}
 AS=SJ,\qquad S=[x_0\ \cdots\ x_d].
\end{equation}
Here $J=S\T AS$ is the symmetrized quotient. Constant entries on each cell give ordinary equitability. For a connected graph this definition agrees with using the positive Perron vector: multiplying $S$ by a positive Perron vector of $J$ gives one of $A$, so its restrictions are proportional to the $x_i$. See Fiol, Garriga and Yebra~\cite{Fiol}, Abiad, Hojny and Zeijlemaker~\cite{Abiad}, and Cançado and Coutinho~\cite{CC}.

If $J$ is a path, positivity forces every edge to join successive cells. With $B_i$ the block from $V_{i-1}$ to $V_i$ and $\lambda_i$ the corresponding weight, \eqref{inter} says precisely
\begin{equation}\label{normalized}
 B_i\T x_{i-1}=\lambda_i x_i,\qquad B_ix_i=\lambda_i x_{i-1},
\end{equation}
where we restrict each vector to its cell when multiplying by a block. In particular every vertex has a neighbour in each adjacent cell. For $V_0=\{u\}$ and $V_d=\{v\}$ the distances of any vertex in $V_i$ from $u,v$ are $i,d-i$. Paths through either endpoint show that two vertices in layers $i,j$ are at distance at most $\min(i+j,2d-i-j)\le d$. Thus the graph is connected and bipartite and has diameter $d$.

The exponential series gives $U(t')S=S\exp(-\ii t'J)$, so transfer in $J$ lifts to the graph when the endpoints are singletons~\cite[Theorem~2.1]{CG}. We recall the walk explicitly for the path used here.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,ink]
\foreach \p/\q/\lab in {0/2/{t\sqrt d},2/4.8/{t\sqrt{2(d-1)}},7.4/10.2/{t\sqrt{2(d-1)}},10.2/12.2/{t\sqrt d}}
\draw (\p,0)--node[above=2pt,black] {$\lab$} (\q,0);
\draw[densely dotted] (4.8,0)--(7.4,0);
\foreach \p/\lab in {0/0,2/1,4.8/2,7.4/{d-2},10.2/{d-1},12.2/d}
\filldraw[fill=white] (\p,0) circle (2.4pt) node[below=4pt,black] {$\lab$};
\end{tikzpicture}

{\small The quotient of the simple graph. Its edge $i-1,i$ has weight $t\sqrt{i(d+1-i)}$.}
\end{center}

\begin{prop}\label{minimal}
The path $tJ_d$ has transfer from $0$ to $d$ at time $\pi/(2t)$.
For any of our realizations it is a minimum-dimensional invariant reduction retaining $e_u$. Its positive layer vectors can be recovered from the simple graph alone.
\end{prop}
\begin{proof}
On the cube, normalized indicators of the Hamming spheres give the quotient $J_d$:
the two degrees across the $i$th interface are $d+1-i$ and $i$.
The adjacency matrix is a sum of $d$ commuting coordinate flips. Exponentiating each flip gives, at time $s$, the two coefficients $\cos s$ and $-\ii\sin s$. Thus the amplitude at the antipode is $(-\ii\sin s)^d$.
Replacing $s$ by $ts$ proves the transfer assertion~\cite{CDEL,VZ}.

The vectors $e_u,Ae_u,\ldots,A^de_u$ are independent: on layer $i$ the first nonzero restriction occurs at power $i$. They belong to every invariant subspace containing $e_u$, and the column space in \eqref{inter} has exactly this dimension. Moreover
\begin{equation}\label{recover}
 (A^ie_u)|_{V_i}=\lambda_1\cdots\lambda_i\,x_i .
\end{equation}
Consequently the desired vector is obtained by counting shortest paths from $u$ to each vertex of $V_i$ and normalizing the resulting column. Equation~\eqref{normalized} then recovers every weight. This proves minimality within invariant reductions, without a uniqueness claim about arbitrary weighted graphs.
\end{proof}

The polynomials behind this reduction also have a simple description. With the convention $\binom{x}{j}=x(x-1)\cdots(x-j+1)/j!$, put
\[
 K_i(x)=\sum_{r=0}^i(-1)^r\binom{x}{r}\binom{d-x}{i-r}.
\]
For $x=0,\ldots,d$ their generating function is $(1-z)^x(1+z)^{d-x}$.
Differentiation gives
$(d-2x)K_i=(i+1)K_{i+1}+(d-i+1)K_{i-1}$, with missing terms zero.
Dividing by $\sqrt{\binom di}$ gives exactly the recurrence of $J_d$.
Indeed the binomially weighted average of the product of two generating functions, at $z$ and $w$, is $(1+zw)^d$ by the binomial theorem. This proves orthogonality with respect to $2^{-d}\binom dx$. For the role of three-term recurrences in state transfer see~\cite{VZ,CCS}.

\subsection{If the quotient must be ordinary equitable}
There is also a canonical answer if only ordinary equitability is permitted. Starting with $\{u\},\{v\}$ and the remaining vertices, repeatedly split each class by the vector of neighbour counts into the current classes. Stop when no class splits. The resulting partition is equitable. Every equitable partition isolating $u,v$ refines it: this holds initially, and equality of counts into finer cells implies equality of counts into their unions. Thus this is the unique coarsest such partition. If $r_{ij}$ is the number of neighbours in class $j$ of a vertex in class $i$, its symmetric weighted quotient has entries $\sqrt{r_{ij}r_{ji}}$, by counting edges both ways. It retains transfer by~\eqref{inter}. It also refines the distance layers, since its indicator space contains every $A^i e_u$. The shortest-path counts are constant on each of its cells, so the further reduction in~\eqref{recover} is available on this quotient as well.

\begin{ex}\label{small}
Here is a small example at scale one, illustrating the reduction in~\cite[Section~2.2]{CG}. Take layers of orders $(1,4,3,4,1)$ with stars at the ends, and use $B$ and $B\T$ for the middle blocks, where
\[
 B=\begin{pmatrix}
 1&1&0\\1&1&0\\1&0&1\\1&0&1
 \end{pmatrix},\qquad
 B\T\1=(4,2,2)\T,\qquad B(2,1,1)\T=3\,\1 .
\]
Ordinary refinement separates the central vertex of degree eight from the two of degree four and stops. The reduction by shortest-path counts instead assigns the entire middle layer the vector $(2,1,1)\T/\sqrt6$. The other two nonsingleton layers have unit vector $\1/2$. The two quotients of this same graph are shown below.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,ink,thick,every node/.style={font=\small}]
\foreach \a/\b/\w/\pos in {0/1/2/above,1/2/2/above,2/3/2/above,1/4/{\sqrt2}/below,4/3/{\sqrt2}/below,3/5/2/above}{
\coordinate (u0) at (0,0);\coordinate (u1) at (1.25,0);\coordinate (u2) at (2.7,.62);
\coordinate (u3) at (4.15,0);\coordinate (u4) at (2.7,-.62);\coordinate (u5) at (5.4,0);
\draw (u\a)--node[\pos,black] {$\w$} (u\b);}
\foreach \i in {0,...,5} \filldraw[fill=white] (u\i) circle (2pt);
\foreach \x/\w in {7/2,8.35/{\sqrt6},9.7/{\sqrt6},11.05/2}
 \draw (\x,0)--node[above,black] {$\w$} ++(1.35,0);
\foreach \x in {7,8.35,9.7,11.05,12.4} \filldraw[fill=white] (\x,0) circle (2pt);
\node[black] at (2.7,-1.12) {Ordinary equitable quotient};
\node[black] at (9.7,-1.12) {Pseudo-equitable quotient $J_4$};
\end{tikzpicture}
\end{center}
Both have transfer at time $\pi/2$. The path on the right has the minimum possible dimension, five.
\end{ex}

\subsection{A rational certificate for the whole quotient}\label{cert}
There is a way to check a proposed realization using only counts in the simple graph. For $z\in V_i$ let $c(z)$ be the number of shortest paths from $u$ to $z$ and define a matrix $W$ by
\[
 W_{zi}=\frac{c(z)}{t^i i!}\quad(z\in V_i),\qquad W_{zj}=0\quad(j\ne i).
\]
By~\eqref{recover}, $W_i=\sqrt{\binom di}\,x_i$ for the path $tJ_d$, since
$\prod_{j=1}^i a_j=i!\sqrt{\binom di}$. Thus with $W_{-1}=W_{d+1}=0$ we obtain
\begin{equation}\label{rational}
 W_0=e_u,\quad W_d=e_v,\qquad
 AW_i=t\big((d-i+1)W_{i-1}+(i+1)W_{i+1}\big).
\end{equation}
Conversely, suppose the columns are positive on their respective layers, vanish elsewhere and satisfy~\eqref{rational}. Taking the inner product of $AW_{i-1}$ with $W_i$ in the two possible ways gives
$i\norm{W_i}^2=(d-i+1)\norm{W_{i-1}}^2$.
Hence $\norm{W_i}^2=\binom di$, and normalization recovers $tJ_d$.
In particular, the identities can be checked after clearing denominators, without estimating a transition amplitude numerically. For the thirteen-vertex example, the middle column of $W$ is $(2,1,1)\T$.

\section{Building one half of the graph}\label{build}
Suppose $d=2m$. We first construct an integer adjacency matrix. We use $B_i$ for its rectangular blocks, and write $f_i$ for the unnormalized vector at rank $i$. Set
\[
 \sigma=512,\qquad M=\sigma^2 d,\qquad C=8192.
\]
Rank zero consists of one vertex with $f_0=(1)$. For the first block use a star with $M$ leaves and $f_1=\1$. Its normalized coupling is $\sqrt M=\sigma\sqrt d$.

For $2\le i\le m$ we seek
\begin{equation}\label{direction}
 B_i\T f_{i-1}=\alpha f_i,\qquad B_i f_i=\beta f_{i-1},
 \qquad \alpha=4i,\quad \beta=\tfrac{\sigma^2}{4}(d+1-i).
\end{equation}
Taking inner products gives $\alpha\|f_i\|^2=\beta\|f_{i-1}\|^2$. After normalization both coefficients are $\sqrt{\alpha\beta}=\sigma a_i$. Thus we may choose the two factors to control the integers that occur in the construction.
In particular, for $1\le i\le m$,
\begin{equation}\label{norm}
 Q_i:=\norm{f_i}^2=16(\sigma/4)^{2i}\binom di .
\end{equation}
This follows by starting with $Q_1=M$ and using $Q_i/Q_{i-1}=(\sigma/4)^2(d+1-i)/i$. It is convenient to take $4i$ instead of $i$ in the first equation of~\eqref{direction}: it ensures that every column capacity is divisible by four times its value. With forward coefficient one, $Q_i$ would instead contain the additional factor $(i!)^2$ relative to $\sigma^{2i}\binom di$. Removing this factorial during the construction is what saves the logarithm.

Call a positive integer \emph{dyadic} if it is a power of two, including $1$.
Our invariant for a layer vector $f$ with largest entry $F$ is
\begin{equation}\label{inv}
 \begin{gathered}
 \text{its distinct entries are }1,2,4,\ldots,F;\\
 C\le c_w:=|\{v:f_v=w\}|\le 16M\quad(w=1,2,4,\ldots,F),\qquad c_F\ge M .
 \end{gathered}
\end{equation}
It holds for the first layer. Bounding each multiplicity separately gives two geometric sums:
\begin{equation}\label{geometric}
 MF^2\le Q:=\norm f^2< 22MF^2,\qquad \sum_v f_v<32MF .
\end{equation}
The bounds hold independently of the number of different entries.

\begin{lem}\label{step}
Let $2\le i\le m$ and suppose $f=f_{i-1}$ satisfies \eqref{inv} and has the prescribed squared norm $Q_{i-1}$. There are a vector $g=f_i$ satisfying \eqref{inv} and a matrix $B=B_i$ with entries in $\{0,\ldots,7\}$ such that
\[
 B\T f=\alpha g,\qquad Bg=\beta f.
\]
Writing $\topb=2^H$ for the largest entry of $g$, we may take
\begin{equation}\label{count}
 \dim g\le \half\dim f+(C+4)H+16M .
\end{equation}
\end{lem}

Before proving the lemma, let us see what it gives. Put $N_i=\dim f_i$. 
By~\eqref{norm}, $Q_i\le 2^{4+8d}$ in the first half, using $\binom di\le2^d$ and $2i\le d$. Thus $H\le5d$ whenever the lemma is used. Since $5(C+4)d<M$, the successive orders satisfy
\[
 N_1=M,\qquad N_i\le N_{i-1}/2+17M,\qquad N_i\le34M .
\]
The bound on every layer is linear in $d$.
The remaining layers are obtained by reflecting the first half about $V_m$, using a single copy of $V_m$ and transposing the blocks in reverse order.
We reflect the \emph{unit} vectors. Since $a_{d+1-i}=a_i$, \eqref{normalized} holds with $\lambda_i=\sigma a_i$ throughout the integer graph. When $d=2$ the two stars already suffice.

\subsection{Choosing the largest entry}
We prove Lemma~\ref{step} in stages. Set $Q^+=\beta Q/\alpha=Q_i$, an integer by~\eqref{norm}. Choose the unique dyadic $\topb=2^H$ for which
\begin{equation}\label{scale}
 4M\topb^2\le Q^+<16M\topb^2 .
\end{equation}
Indeed, allowing arbitrary integer exponents first gives a partition of the positive real axis. By \eqref{geometric},
\[
 \tfrac14\sqrt{\beta/\alpha}<\topb/F<4\sqrt{\beta/\alpha}.
\]
In our range $\sqrt{\beta/\alpha}\ge128$, so $\topb>F$. Two numbers will be useful:
\begin{equation}\label{hp}
 h=\frac{\alpha\topb}{F},\qquad p=\frac{\beta F}{\topb},
 \qquad 256\le h,p\le M/128 .
\end{equation}
For the bounds, both numbers lie between $\sqrt{\alpha\beta}/4$ and $4\sqrt{\alpha\beta}$, and $2\le a_i\le d$ for an interface under consideration. Here $h$ is integral because $F$ and $\topb$ are powers of two and $F<\topb$; $p$ need not be integral.

\subsection{The two sums to be prescribed}
A row $v$ has weight $w=f_v$ and a budget of $\beta w$. A column of value $b$ is a box that must receive total weight $\alpha b$. Placing one token of row $v$ in this box contributes $w$ to the box and costs $b$ from its row budget. The number placed in box $j$ from row $v$ is the entry $B_{vj}$. Filling the boxes and spending the budgets are precisely the two equations of the lemma.

We process $b=1,2,4,\ldots,\topb/2$ in that order. A token is a unit of incidence at the current scale: two unspent tokens of the same row become one at the next scale. At the beginning of a stage let $P_v$ be the remaining budget of row $v$ divided by $b$, and let $R$ denote the part of $Q^+$ not yet assigned. We maintain
\begin{equation}\label{rem}
 P_v\in\mathbb Z_{\ge0},\qquad b^2\mid R,\qquad
 b\sum_v P_v f_v=\alpha R .
\end{equation}
These assertions hold initially. A row must give an odd number of tokens precisely when $P_v$ is odd: after using $r_v$ tokens its new count is $(P_v-r_v)/2$. Take one compulsory token from each odd row and call their total weight $T$. All further requests will be in pairs from one row. The number $n_b$ of new boxes is chosen in the residue class
\begin{equation}\label{modfour}
 n_b\equiv R/b^2\pmod 4 .
\end{equation}
Then $R-n_b b^2$ is divisible by $(2b)^2$. Once these boxes have been filled within the budgets, their cost weighted by the row weights is $\alpha n_b b^2$; this gives the last identity in~\eqref{rem} at the next stage.

The following elementary fact will let us select pairs and assemble groups of equal weight.
\begin{lem}\label{coins}
Suppose the available coins have dyadic values dividing a power of two $u$, and total value $V$. If $0\le y\le V$ and $y\equiv V\pmod u$, descending greedy selection makes $y$. In particular, coins of total value $ku$ can be divided into $k$ groups of value $u$.
\end{lem}
\begin{proof}
At denomination $a$ take as many coins as possible without exceeding the remaining target. If some are left, the new target is below $a$; the total of the strictly smaller coins is congruent to that target modulo $a$, hence at least as large. If all are taken the same inequality follows by subtraction. Congruence is preserved on passing to $a/2$, so the process terminates at zero. For the last assertion select $u$ repeatedly.
\end{proof}

\subsection{Filling columns of non-dyadic capacity}\label{lower}
Put $L=\alpha b$. Our choice $\alpha=4i$ makes $L$ a multiple of $4b$, though usually not a power of two. Let
\[
 u=\min(b,F),\qquad
 D=\min\{F,\text{ largest power of two at most }L/4\}.
\]
We allow rows of weight at most $D$ to participate. Since $i\ge2$, $u\le D$.
A row not previously allowed has its full budget and an even count $P_v$:
at the first stage $\beta$ is even, and at a later first appearance its weight exceeds $L/8\ge b$ and is dyadic. This also proves that any row still excluded has even count. Thus every compulsory token has weight at most $L/8$.

Take $n_b$ least subject to~\eqref{modfour} and $n_b\ge C+2T/L$. Then
\begin{equation}\label{nb}
 C\le n_b<C+4+2T/L<9M .
\end{equation}
Indeed, $T$ is at most $16M$ times the sum of the powers of two up to $L/8$, which is less than $L/4$. Thus every lower multiplicity is controlled before we fill a single box.

\paragraph{A single residue correction.}
After the compulsory tokens have been set aside, count each available pair from a row of weight $w<u$ as a coin of value $w$. Their total coin value is
\[
 V=\sum_{f_v<u}\floor{P_v/2} f_v .
\]
Use Lemma~\ref{coins} to select coins of total value $y=V\bmod u$, with $0\le y<u$. Each selected coin contributes two actual tokens. Take these tokens together with the compulsory tokens of weights at most $u$. Their combined weight is a multiple of $2u$. Indeed, the total token weight in~\eqref{rem} is $\alpha R/b$, divisible by $2u$; the unused smaller pairs weigh $2(V-y)$, unused pairs of weight-$u$ rows weigh multiples of $2u$, and every larger token already weighs a multiple of $2u$.

Combine the selected material of weights at most $u$ into packages of weight $2u$ by Lemma~\ref{coins}. Keep the larger compulsory tokens as single items.
Each item weighs at most $L/4$ and together they weigh
$T+2y<T+2u\le n_bL/2$. Put each into a box with enough free space. If an item failed to fit, every box would already be more than three quarters full. This proves that the placement succeeds, and every residual capacity is a multiple of $2u$.

\paragraph{One binary expansion per box.}
To fill a residual capacity, use as many pairs of weight-$D$ rows as possible, then use pairs from $D/2,D/4,\ldots,u$, in that order. These pair weights are $2D,D,\ldots,2u$. Only the largest denomination can be requested more than once in a box. When $D<F$ we have $L<8D$, so even that denomination is requested at most three times. For each weight assign the requested pairs cyclically to its rows, processing one box at a time and continuing the cycle across boxes. We verify next that these requests fit the budgets. This verification also justifies the selection of the boxes even before we know how much total norm remains.

\begin{ex}\label{example}
To illustrate just the expansion, take $i=5$ and $b=4$. A box has capacity $80$. If $F\ge32$, then $u=4$ and $D=16$. After the residue correction, suppose the box contains a package of weight $8$ and has residual capacity $72$. The pair weights are $32,16,8$. The expansion $72=2\cdot32+8$ requests two pairs from rows of weight $16$ and one pair from a row of weight $4$. No pair from a row of weight $8$ is needed. In particular, the odd factor five in the original capacity causes no further divisibility condition.
\end{ex}

\subsection{Why the requests fit}\label{budgets}
The total use of a row at one stage and its contribution to one box are different quantities. We check both by induction on $b$. A bound of $a$ tokens at each earlier stage costs less than $ab$ in total, since $1+2+\cdots+b/2<b$.

\paragraph{Rows of weight $w<F$ while $b\le w$.}
Such a row is either excluded or receives at most
\[
 1+2\ceil{3n_b/C}\le 3+54M/C\le M/128
\]
tokens at this stage, including the possible compulsory token. Indeed, pairs of this weight are used only in the binary expansions. Even including the current requests, the cost through all stages $b\le w$ is at most
\[
 2wM/128\le \beta w/8,\qquad\text{since }\beta\ge M/8 .
\]
Hence every request fits. Within any one box there is at most one compulsory token of this row and there are at most three pairs of its weight. The entry is at most seven, independently of the number of boxes.

\paragraph{Rows of weight $w<F$ once $b>w$.}
Here $w<u$ and the only optional tokens come from the residue correction.
Set $x=\beta w/b$. If $x\ge8$, all previous stages with $b'>w$ also had parameter at least eight. Inductively assume that at most three tokens of this row were used at each such stage. Its current count satisfies
\begin{equation}\label{rich}
 P_v\ge 7x/8-3\ge x/2 .
\end{equation}
Thus a pair is available. Every denomination from $u/2$ down to $w$ is present and has this property. Since $y<u$, descending greedy selection uses at most one coin at each of these denominations: the target before denomination $w'$ is less than $2w'$. Counting the compulsory token proves the inductive bound of three. If $x<8$, the entire count $P_v\le x$ is at most seven and selection never exceeds it. Such a row will never again have parameter at least eight.

\paragraph{Rows of weight $F$.}
There are $c_F\ge M$ of them. At any stage the total request per such row, including a possible compulsory token, is at most
\[
 1+2\left\lceil\frac{n_b L}{2F c_F}\right\rceil
 \le 3+\frac{(C+4)h}{2M}+\frac{2T}{FM}<100 .
\]
Here $L\le hF/2$, $T<32MF$ by~\eqref{geometric}, and $h\le M/128$. Before this stage, the previous uses have cost less than $100b$, so the available count is at least $p-100\ge156$. In a single box fewer than $c_F$ pairs of this weight are requested, since $L/(2F)\le h/4<M$. The cyclic assignment therefore gives at most one pair of a given row in the box. Its entry is at most three.

These estimates use only earlier stages and the current requests. They justify the construction and preserve~\eqref{rem}. They also imply~\eqref{rich} at $b=\topb$ for all $w<F$ with $\beta w/\topb\ge8$, before any largest boxes are filled.

\subsection{The largest boxes: one exchange argument}\label{top}
After the lower stages, \eqref{rem} shows that the number $n$ of remaining boxes of value $\topb$ is an integer. In fact
\begin{equation}\label{left}
 n=\frac{Q^+-\sum_{b<\topb}n_b b^2}{\topb^2},\qquad M\le n<16M ,
\end{equation}
where all sums over levels are dyadic. This follows from \eqref{scale} and \eqref{nb}, since
$\sum_{b<\topb} b^2=(\topb^2-1)/3$.
The remaining tokens have total weight $nhF$, and a row of weight $w$ has
\begin{equation}\label{interval}
 P_v\le x_w:=pw/F,\qquad
 P_v\ge x_w/2\quad\text{if }w<F\text{ and }x_w\ge8
\end{equation}
by~\eqref{rich}. We must avoid concentrating many tokens from a single row in one box. We use a single exchange argument for this purpose.

\begin{lem}\label{switch}
Suppose $N$ objects have a symmetric irreflexive conflict relation of maximum degree $\Delta$. If $r$ is a positive integer, $r\mid N$ and $N>2r\Delta$, the objects can be partitioned into groups of $r$ without a conflicting pair in any group.
\end{lem}
\begin{proof}
Start with arbitrary equal groups. Choose an object $X$ involved in a conflict within its group $U$. At most $r\Delta$ objects lie in groups containing a neighbour of $X$, including all of $U$. At most $r\Delta$ objects conflict with some member of $U$. Swap $X$ with any object outside both sets. The swap removes at least one internal conflict and creates none. Iteration terminates.
\end{proof}

Give each token the colour of its row. For successive powers of two $w<F$, starting at one, collect the original tokens of weight $w$ and all bundles carried to that weight. Their number is even: the entire weight $nhF$ and every larger weight are divisible by $2w$. Pair the objects, each pair becoming a bundle of weight $2w$. Declare objects to conflict if they share a colour. An object of weight $w$ conflicts with at most
\[
 \sum_{v\text{ represented in the object}}P_v
 \le \frac pF\sum_{v\text{ represented in the object}} f_v\le x_w
\]
others, since we sum over distinct colours.
If $x_w<8$, pair arbitrarily: each represented colour has at most seven tokens in the entire remaining allocation.
If $x_w\ge8$, the original tokens at this level alone number at least $Cx_w/2\ge8x_w$, by~\eqref{interval}. Apply Lemma~\ref{switch} with $r=2$. Merging disjoint colour sets does not increase the largest multiplicity of a colour.

At weight $F$, include all original tokens of this weight as individual objects.
There are now $nh$ objects and each conflicts with at most $p$ others.
Since $n\ge M>2p$, Lemma~\ref{switch} with $r=h$ partitions them directly into the $n$ boxes. No colour occurs more than seven times in one box. This argument also covers $F=1$, in which case there were no pairing steps.

\subsection{Counting the boxes}
All budgets have been spent and the prescribed sums hold. Equations~\eqref{nb} and~\eqref{left} give~\eqref{inv}. To prove \eqref{count}, charge to each old row its contribution to the terms involving $T$ in~\eqref{nb}. At its first eligible scale $b_0$, a row of weight $w$ contributes nothing, since its count is even. As $w\le\alpha b_0/4$, the total charge at subsequent scales is at most
\[
 \sum_{j\ge1}\frac{2w}{\alpha\,2^jb_0}\le\half .
\]
Thus the lower boxes number at most $\frac12\dim f+(C+4)H$.
Adding the largest boxes proves Lemma~\ref{step}.
Every choice can be made deterministically, for example by ordering rows, boxes and admissible exchanges.

\section{From integer entries to ordinary edges}\label{simple}
\begin{lem}\label{clones}
Let $K$ be a positive integer. Consider a loopless undirected graph with integer weights between zero and $K$. Let two nonadjacent vertices be distinguished and every positive weight incident to them be one. There is a simple graph with the two distinguished vertices still singletons whose symmetrized equitable quotient is $K$ times the original adjacency matrix.
\end{lem}
\begin{proof}
Replace every other vertex by a fibre indexed by $\mathbb Z/K^2\mathbb Z$.
For an internal edge of weight $c$, order its two ends arbitrarily and join $x$ in the first fibre to $x+j$ in the second for $0\le j<Kc$.
There are no repetitions because $Kc\le K^2$. This is a $Kc$-regular bipartite block. Replace each edge at a distinguished vertex by a full star to the corresponding fibre. On the normalized indicators the internal blocks have coefficients $Kc$ and the stars have coefficients $\sqrt{K^2}=K$.
\end{proof}

Apply this lemma with $K=8$. The integer endpoint stars have weight one.
The resulting simple graph has order $2+64(N_{\rm int}-2)$, where $N_{\rm int}$ is the order before replacement. Composing the normalized fibre map with our layer vectors gives a positive unit column on each new layer and quotient $8\sigma J_d=tJ_d$.
This exhibits both quotients: collapsing the fibres is ordinary equitable, while the further reduction to the minimum path uses positive layer vectors.

\subsection{Odd distances without changing the quotient}
Use a graph $H_t$ on four layers of orders $1,3t^2,3t^2,1$. Take full stars at the ends and a simple $2t$-regular bipartite middle block, for example the cyclic construction just used with modulus $3t^2$. Its quotient on normalized indicators has edge weights $t\sqrt3,2t,t\sqrt3$, so it realizes $tJ_3$.

For odd $d\ge5$ take the Cartesian product of the even construction at distance $d-3$ with $H_t$. To see why the quotient itself is preserved, take any two realizations of $tJ_a,tJ_b$ with the columns $X_i,Y_j$ from~\eqref{rational}. Put $Z_k=\sum_{i+j=k}X_i\otimes Y_j$. Then
\[
 (A_G\otimes I+I\otimes A_H)Z_k
 =t\big((a+b-k+1)Z_{k-1}+(k+1)Z_{k+1}\big).
\]
Indeed the coefficients of a fixed tensor with indices $r+s=k-1$ add to $(a-r)+(b-s)=a+b-k+1$, and for $r+s=k+1$ they add to $r+s=k+1$. Terms with an index outside its range have coefficient zero. The columns $Z_k$ are positive on the disjoint classes of equal total distance, with singleton endpoints. The converse in Section~\ref{cert} gives $tJ_{a+b}$. In our application the order increases by the fixed factor $6t^2+2$, and the maximum layer size by at most the same factor. Use $H_t$ alone for $d=3$.

For even $d$ the order is at most $2+64\cdot34M(d-1)$. For both parities the largest layer has $O(d)$ vertices, so each of the $d$ consecutive blocks has $O(d^2)$ edges. Proposition~\ref{minimal} gives transfer at $\pi/(2t)=\pi/8192$. This proves the upper bounds in Theorem~\ref{main}.

\section{Lower bounds for arbitrary transfer graphs}\label{speed}
Here no quotient is assumed. We give a simultaneous estimate on the number of edges and the number of vertices. It also explains why the distinction between the two parameters matters.

\begin{prop}\label{speedprop}
If transfer at distance $d$ occurs in a simple graph at time $\tau$, then its numbers of vertices and edges satisfy
\[
 |V|\ge d^2/(2\tau),\qquad |E|\ge d^3/(4\tau^2).
\]
\end{prop}
\begin{proof}
Consider the distance layers from the initial vertex. Let $n_i$ be their orders and $e_i$ the number of edges from layer $i$ to layer $i+1$, for $0\le i<d$; write $n_d$ for the last order needed. Put $\ell_i=1/\sqrt{e_i}$. Define a diagonal matrix $X$ whose value on layer $k$ is $\sum_{0\le i<\min(k,d)}\ell_i$. Vertices in other components, if any, receive value zero.

Write $z(s)=\exp(-\ii s A)e_u$ and let $z_i$ denote its part on layer $i$. Since edges span at most one level, the only contributions to the derivative of $z^*Xz$ come from consecutive layers. The corresponding adjacency block has Frobenius norm $\sqrt{e_i}$. Consequently
\[
 \left|\frac{d}{ds}(z^*Xz)\right|
 =|z^*\ii(AX-XA)z|
 \le 2\sum_{i<d}\ell_i\sqrt{e_i}\,\norm{z_i}\norm{z_{i+1}}\le 2,
\]
where the last inequality uses $2ab\le a^2+b^2$ and $\norm z=1$.
At transfer the expectation has increased by $\sum_{i<d}\ell_i$. Hence Cauchy--Schwarz gives
\[
 d^2\le\Big(\sum_{i<d}\ell_i\Big)\Big(\sum_{i<d}\sqrt{e_i}\Big)
 \le 2\tau\sum_{i<d}\sqrt{e_i}.
\]
The last sum is at most $\sum_{i<d}\sqrt{n_i n_{i+1}}\le |V|$, and also at most $\sqrt{d|E|}$. These are the two bounds.
\end{proof}

The minimum positive transfer time of a simple unweighted graph is at most $\pi/\sqrt2$ by Coutinho, Juliano and Spier~\cite[Theorem~14 in the preprint]{CJS}. Applying Proposition~\ref{speedprop} at the minimum transfer time gives
\[
 |V|\ge \frac{d^2}{\sqrt2\,\pi},\qquad |E|\ge\frac{d^3}{2\pi^2}.
\]
This completes the proof of Theorem~\ref{main}. The time theorem is used only for the unrestricted lower bounds; the construction proves transfer directly.

\section{The cost of ordinary equitability}\label{ordinary}
For an ordinary equitable partition with symmetrized path quotient, write $n_i$ for the cell orders and $b_i,c_i$ for the forward and backward degrees at interface $i$. If the squared weight there is $q_i$, then
\[
 b_i c_i=q_i,\qquad n_{i-1}b_i=n_ic_i,\qquad
 n_k=\frac{\prod_{i=1}^k q_i}{(c_1\cdots c_k)^2}
\]
when $n_0=1$. Denote the squarefree part of a positive integer $a$ by $\sfpart(a)$; thus $a/\sfpart(a)$ is a square.
For $tJ_d$ the numerator is $t^{2k}(k!)^2\binom dk$, so every integer $t\ge1$ gives the same obstruction:
\begin{equation}\label{square}
 n_k=\sfpart\left(\binom dk\right)z_k^2,\qquad z_k\in\mathbb Z_{>0}.
\end{equation}

\begin{prop}
For $d\ge2$ and every fixed positive integer $t$,
\[
 2^d\exp(-O(\sqrt d))\le E_t(d)\le 2+t^2(2^d-2).
\]
\end{prop}
\begin{proof}
Put $H_m=\operatorname{lcm}(1,\ldots,m)$. For every prime $p$ the factorial valuation formula gives
\[
 v_p\binom dk=\sum_{j\ge1}
 \left(\floor{d/p^j}-\floor{k/p^j}-\floor{(d-k)/p^j}\right)
 \le\floor{\log_p d},
\]
since the summands are zero or one. The square root of the largest square dividing $\binom dk$ therefore divides $H_{\floor{\sqrt d}}$. Summing \eqref{square} gives at least $2^d/H_{\floor{\sqrt d}}^2$ vertices.

For completeness, $H_{2m}/H_m$ divides $\binom{2m}{m}$: for each prime there is at most one of its powers in $(m,2m]$, and that power contributes one to the valuation sum. Iterating $H_{2m}\le 4^mH_m$ at powers of two and rounding up gives $\log H_m=O(m)$.

For the upper bound apply Lemma~\ref{clones} to the $d$-cube, with $K=t$ and the antipodes distinguished. Group all fibres at a given Hamming weight. In each direction a vertex has the same number of neighbours as every other vertex in its layer, since each internal block is regular and the extreme blocks are stars. The quotient is $tJ_d$.
\end{proof}

Together with the construction and Section~\ref{speed}, this proves Theorem~\ref{separation}.

\section{Further questions}
The constants are large. For example, the first layer alone has $2^{24}d$ vertices. How small can the leading constant in the quadratic bound be? Can one achieve quadratic order at time $\pi/2$? A stronger requirement is to realize $J_d$ itself in quadratic order. At unit scale the first layer would have only $d$ vertices.

More generally, for a path with prescribed positive weights, which obstructions to a small pseudo-equitable realization come from the individual interfaces, and which depend on a whole sequence of them? The product of the two directional factors determines the walk, but their ratio governs the arithmetic cost of representing it. A useful first case would be to characterize the symmetric paths for which a choice of factors yields small integral norms at all ranks.

\subsection*{AI statement}

The idea to explore pseudo-equitable realizations of Krawtchouk polynomials comes from the authors. We used several rounds of interaction with generative AI (ChatGPT 5.6 onwards, and finally ChatGPT 6.3) to successively improve on the asymptotics, and also on the clarity and simplicity of the arguments, until we finally obtained the optimality displayed in this work. It was also an unpublished conjecture of the authors that equitable realizations could not work. All proofs in the manuscript were mostly derived by generative AI. The authors, however, remain fully responsible for the entire content of this work. 

\subsection*{Funding acknowledgement}

The authors acknowledge support from Fundação de Amparo à Pesquisa do Estado de Minas Gerais (FAPEMIG) and Conselho Nacional de Desenvolvimento Científico e Tecnológico (CNPq). Gabriel Coutinho also acknowledges an R\&D cooperation agreement between Banco Inter and UFMG.

\begingroup\small
\bibliographystyle{plain}
\bibliography{transfer}

@article{CDEL,
 author={Christandl, Matthias and Datta, Nilanjana and Ekert, Artur and Landahl, Andrew J.},
 title={Perfect state transfer in quantum spin networks},
 journal={Physical Review Letters}, volume={92}, pages={187902}, year={2004},
 doi={10.1103/PhysRevLett.92.187902}}

@article{VZ,
 author={Vinet, Luc and Zhedanov, Alexei},
 title={How to construct spin chains with perfect state transfer},
 journal={Physical Review A}, volume={85}, pages={012323}, year={2012},
 doi={10.1103/PhysRevA.85.012323}}

@article{Fiol,
 author={Fiol, M. A. and Garriga, E. and Yebra, J. L. A.},
 title={Locally pseudo-distance-regular graphs},
 journal={Journal of Combinatorial Theory, Series B}, volume={68}, pages={179--205}, year={1996},
 doi={10.1006/jctb.1996.0063}}

@article{Abiad,
 author={Abiad, Aida and Hojny, Christopher and Zeijlemaker, Sjanne},
 title={Characterizing and computing weight-equitable partitions of graphs},
 journal={Linear Algebra and its Applications}, volume={645}, pages={30--51}, year={2022},
 doi={10.1016/j.laa.2022.03.003}}

@article{CG,
 author={Coutinho, Gabriel and Guo, Krystal},
 title={Selected open problems in continuous-time quantum walks},
 journal={Special Matrices}, volume={12}, pages={20240025}, year={2024},
 doi={10.1515/spma-2024-0025}}

@article{Size,
 author={Coutinho, Gabriel},
 title={Quantum walks and the size of the graph},
 journal={Discrete Mathematics}, volume={342}, pages={2765--2769}, year={2019}}

@article{CJS,
 author={Coutinho, Gabriel and Juliano, Emanuel and Spier, Thom{\'a}s Jung},
 title={The spectrum of symmetric decorated paths},
 journal={Linear Algebra and its Applications}, volume={711}, pages={17--39}, year={2025},
 note={Preprint: \href{https://arxiv.org/abs/2305.09406}{arXiv:2305.09406}},
 doi={10.1016/j.laa.2025.02.011}}

@misc{Kay,
 author={Kay, Alastair},
 title={The perfect state transfer graph limbo},
 year={2018}, howpublished={\href{https://arxiv.org/abs/1808.00696}{arXiv:1808.00696}}}

@misc{CC,
 author={Can{\c c}ado, Frederico and Coutinho, Gabriel},
 title={Quotient graphs and stochastic matrices},
 year={2024}, howpublished={\href{https://arxiv.org/abs/2411.09157}{arXiv:2411.09157}}}

@misc{CCS,
 author={Can{\c c}ado, Frederico and Coutinho, Gabriel and Spier, Thom{\'a}s Jung},
 title={Orthogonal polynomials, quantum walks and the {Prouhet--Tarry--Escott} problem},
 year={2025}, howpublished={\href{https://arxiv.org/abs/2509.09948}{arXiv:2509.09948}}}
\endgroup
\end{document}